\documentclass[11pt,a4paper]{article}
\usepackage[margin=3cm,footskip=30pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amsthm,amssymb,mathtools}
\usepackage{microtype}
\usepackage{indentfirst,enumitem,needspace,etoolbox}
\usepackage{tikz}
\usepackage{hyperref}
\usepackage{bookmark}
\usepackage[all]{hypcap}
\hypersetup{
  colorlinks=true,linkcolor=blue,citecolor=red,urlcolor=blue,
  bookmarksnumbered=true
}

\makeatletter
\renewcommand{\section}{\@startsection{section}{1}{\z@}%
  {2.46ex plus .6ex minus .2ex}{1.2ex plus .2ex}%
  {\normalfont\large\bfseries\centering}}
\renewcommand{\subsection}{\@startsection{subsection}{2}{\z@}%
  {2ex plus .5ex minus .2ex}{.8ex plus .2ex}%
  {\normalfont\normalsize\bfseries}}
\makeatother
\renewenvironment{abstract}{%
  \vspace{-6pt}%
  \begin{center}\normalfont\bfseries\abstractname\vspace{-5pt}\end{center}%
  \begin{list}{}{%
    \setlength{\leftmargin}{36pt}\setlength{\rightmargin}{36pt}%
    \setlength{\listparindent}{1.5em}\setlength{\itemindent}{1.5em}%
    \setlength{\parsep}{0pt}\setlength{\topsep}{0pt}}%
  \item\relax\normalfont
}{\end{list}\vspace{3.2pt}}
\newcommand{\keywords}[1]{\par\smallskip\noindent\textbf{Keywords.} #1\par}
\newcommand{\msc}[1]{\par\noindent\textbf{Mathematics Subject Classification.} #1\par}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{conjecture}{Conjecture}[section]
\newtheorem{claim}[theorem]{Claim}
\theoremstyle{definition}

\theoremstyle{remark}

\setlist[enumerate,1]{wide=17pt,nosep,label=(\roman*),ref=\roman*,
  font=\normalfont,labelsep=.333em}

\apptocmd{\thebibliography}{%
  \setlength{\itemsep}{1pt plus .5pt minus .7pt}%
  \setlength{\parsep}{0pt}\setlength{\parskip}{0pt}}{}{}

\begin{document}

\title{Hamiltonicity near semicomplete digraphs}
\author{Ke Zhao\thanks{Corresponding author: zk01gt@163.com}  \quad	Gengtao Liu \\\small{School of Mathematics and Statistics, Ningxia University, Yinchuan, 750021, China}\\ }
\date{}

\maketitle
\begin{abstract}
Let $k$ be a nonnegative integer. We give a deterministic $n^{O(k+1)}$-time algorithm for finding a Hamilton cycle in a digraph $D$ of order $n$ obtained from a semicomplete digraph by adding at most $k$ vertices, or deciding that no such cycle exists. This confirms a conjecture of Bang-Jensen and Gutin and a recent conjecture of Bang-Jensen and Wang on split digraphs. For each fixed $k$, we also give a polynomial-time algorithm for finding a cycle of maximum vertex weight containing a prescribed set $W$ with $1\le |W|\le k$ and $D-W$ semicomplete, even when the cyclic order of $W$ is prescribed.
\msc{05C45, 05C20, 05C85.}
\end{abstract}

\section{Introduction}\label{intro}

The problem of deciding whether a digraph contains a Hamilton cycle is NP-complete. A \textbf{Hamilton cycle} of a digraph $D$ is a cycle containing all vertices of $D$.

However, the Hamilton cycle problem can be solved in polynomial time for several special classes of digraphs. A digraph is \textbf{semicomplete} if every two distinct vertices are adjacent, and a \textbf{tournament} is a semicomplete digraph with no cycle of length two. Camion's theorem for tournaments extends to semicomplete digraphs: a semicomplete digraph of order at least two has a Hamilton cycle if and only if the digraph is strong, and such a cycle can be found in polynomial time (see~\cite{BG}). Bang-Jensen, Manoussakis and Thomassen~\cite{BMT} proved that the problem of finding a Hamilton path with prescribed initial and terminal vertices in a semicomplete digraph can also be solved in polynomial time. Bang-Jensen, Gutin and Yeo~\cite{BGY} gave a polynomial-time algorithm for the Hamilton cycle problem in semicomplete multipartite digraphs. For further results on Hamilton cycles in generalizations of tournaments, see~\cite{BGS,BJsurvey,BG}.

The polynomial solvability of the Hamilton path problem with prescribed ends led Bang-Jensen, Manoussakis and Thomassen~\cite{BMT} to ask whether, for every fixed positive integer $k$, one can decide in polynomial time whether a semicomplete digraph has a Hamilton cycle containing $k$ prescribed arcs. Bang-Jensen and Gutin~\cite{BGS,BG} gave an equivalent formulation in terms of digraphs obtained by adjoining a bounded number of vertices to a semicomplete digraph.

\begin{conjecture}\label{conj:BG}
For every fixed nonnegative integer $k$, the Hamilton cycle problem is polynomial-time solvable for digraphs $D$ with a set $W\subseteq V(D)$ of at most $k$ vertices such that $D-W$ is semicomplete.
\end{conjecture}

Conjecture~\ref{conj:BG} is Conjecture~7.4.3 in~\cite{BG}. The result of Bang-Jensen, Manoussakis and Thomassen~\cite{BMT} implies the conjecture for $k=1$: if $D-w$ is semicomplete, a Hamilton cycle of $D$ consists of a Hamilton path of $D-w$ from an out-neighbour of $w$ to an in-neighbour of $w$, together with the two corresponding arcs incident with $w$ (the case $|V(D)|=2$ is immediate). If $k$ is part of the input, the problem is NP-complete, even for split digraphs~\cite{BJW}. A \textbf{split digraph} is a digraph whose vertex set can be partitioned into an independent set and a set inducing a semicomplete digraph. Bang-Jensen and Wang~\cite[Conjecture~1.3]{BJW} restated Conjecture~\ref{conj:BG} and noted that the problem remained open even when $k=2$. They formulated the following conjecture for split digraphs.

\begin{conjecture}\label{conj:split}
For every fixed nonnegative integer $k$, the Hamilton cycle problem is polynomial-time solvable for split digraphs $D$ having a partition $(W,V(D)\setminus W)$ in which $W$ is independent, $|W|\le k$ and $D-W$ is semicomplete.
\end{conjecture}

Conjecture~\ref{conj:split} is Conjecture~1.4 in~\cite{BJW}. Clearly, Conjecture~\ref{conj:BG} implies Conjecture~\ref{conj:split}. In this paper, we confirm both conjectures by proving the following theorem.

\begin{theorem}\label{main}
Let $k\ge0$ be an integer and let $D$ be a digraph of order $n\ge2$ such that $D-W$ is semicomplete for some $W\subseteq V(D)$ with $|W|\le k$. There exists a deterministic $n^{O(k+1)}$-time algorithm which finds a Hamilton cycle in $D$ or decides that no such cycle exists.
\end{theorem}

Theorem~\ref{main} also resolves the conjecture of Bang-Jensen, Manoussakis and Thomassen~\cite[Conjecture~7.4.1]{BG} on Hamilton cycles containing prescribed arcs, and the conjecture of Bang-Jensen and Gutin~\cite[Conjecture~7.4.14]{BG} on Hamilton cycles avoiding prescribed arcs.

\begin{corollary}\label{cor}
Let $k\ge0$ be an integer, let $D$ be a semicomplete digraph of order $n\ge2$ and let $F\subseteq A(D)$ with $|F|\le k$. In time $n^{O(k+1)}$ one can find a Hamilton cycle of $D$ containing all arcs of $F$, or decide that no such cycle exists. The same time bound holds for finding a Hamilton cycle of $D-F$ or deciding that no such cycle exists.
\end{corollary}

We also consider the problem of finding a cycle of maximum vertex weight subject to a prescribed cyclic order on a set of vertices $W$. K\"uhn and Osthus~\cite{KO} and K\"uhn, Osthus and Young~\cite{KOY} studied degree conditions for $k$-ordered digraphs and $k$-ordered Hamiltonian digraphs, respectively. Their existence results require a cycle for every choice of an ordered $k$-tuple of distinct vertices. We consider the algorithmic problem for a fixed set and a given order: for a nonempty vertex set $W$ and a cyclic order $\sigma$ of $W$, a \textbf{$(W,\sigma)$-ordered cycle} is a cycle containing every vertex of $W$ in the order $\sigma$. Bang-Jensen and Gutin~\cite{BGweight} gave polynomial-time algorithms for finding vertex-heaviest paths and cycles in quasi-transitive digraphs with nonnegative vertex weights. A digraph is \textbf{quasi-transitive} if $x,z$ are adjacent whenever $x,y,z$ are distinct vertices with $xy,yz\in A(D)$. For each fixed $k\ge1$, the class of digraphs considered in Theorem~\ref{main} and the class of quasi-transitive digraphs intersect, but neither contains the other. Indeed, a directed path on three vertices is not quasi-transitive, but deleting one end gives a semicomplete digraph. An independent digraph of order greater than $k+1$ is quasi-transitive but cannot be made semicomplete by deleting at most $k$ vertices. Thus the two results concern different extensions of the vertex-heaviest cycle problem in semicomplete digraphs.

\begin{theorem}\label{weighted}
Let $k\ge1$ be an integer, let $D$ be a digraph of order $n\ge2$ and let $W\subseteq V(D)$ with $1\le |W|\le k$ such that $D-W$ is semicomplete. Assign a nonnegative integer weight to every vertex of $D$. Given $D$, $W$ and the weights, one can find a maximum-weight cycle containing $W$, or decide that no such cycle exists, in time $n^{O(k)}$ up to a polynomial factor in the bit length of the weights. For every given cyclic order $\sigma$ of $W$, the same time bound holds for finding a maximum-weight $(W,\sigma)$-ordered cycle or deciding that no such cycle exists.
\end{theorem}

In particular, taking all vertex weights equal to one gives the longest cycle through $W$. Enumerating the subsets of a set of at most $k$ vertices whose deletion makes the digraph semicomplete gives a longest cycle without the requirement that every vertex of $W$ lie on the cycle (see Section~\ref{sec:ordered}). Theorem~\ref{weighted} also permits the maximization of a nonnegative vertex weight over cycles in a semicomplete digraph containing a fixed number of prescribed arcs in a given cyclic order, by adding one new vertex on each prescribed arc as in the proof of Corollary~\ref{cor}. The proofs of Theorems~\ref{main} and~\ref{weighted} use the same path-merging argument.

The paper is organized as follows. Section~2 contains terminology and preliminary results. Section~3 presents a sketch of the proof of Theorem~\ref{main}, the necessary auxiliary lemmas and the complete proof. Section~4 proves Theorem~\ref{weighted}.

\section{Terminology and preliminaries}\label{prelim}
Notation and terminology not defined here follow Bang-Jensen and Gutin~\cite{BG}. All digraphs are finite and have neither loops nor parallel arcs. For a digraph $D$, $\boldsymbol{V(D)}$ and $\boldsymbol{A(D)}$ denote the \textbf{vertex set} and \textbf{arc set} of $D$, respectively. The notation $x\to y$ means that $xy\in A(D)$. For $X\subseteq V(D)$, let $\boldsymbol{D[X]}$ be the \textbf{induced subdigraph} on $X$ and let $D-X=D[V(D)\setminus X]$. For $F\subseteq A(D)$, let $\boldsymbol{D-F}$ be the digraph obtained by deleting $F$.

For $v\in V(D)$, let $\boldsymbol{N_D^+(v)}=\{u\in V(D):vu\in A(D)\}$ and $\boldsymbol{N_D^-(v)}=\{u\in V(D):uv\in A(D)\}$ denote the \textbf{out-neighbourhood} and \textbf{in-neighbourhood} of $v$, respectively. All \textbf{paths} and \textbf{cycles} are directed; paths may have order one, and cycles have order at least two. For a path $P$, $\boldsymbol{x_P}$ and $\boldsymbol{y_P}$ denote the initial and terminal vertices of $P$, respectively. Two paths are \textbf{disjoint} if their vertex sets are disjoint. A digraph $D$ is \textbf{strong} if $D$ contains an $(x,y)$-path for every two distinct vertices $x,y\in V(D)$. A digraph is \textbf{$s$-strong} if it has more than $s$ vertices and remains strong after deleting any set of fewer than $s$ vertices. For distinct vertices $u_1,v_1,\ldots,u_r,v_r$ of $D$, a \textbf{spanning linkage} consists of disjoint $(u_i,v_i)$-paths $P_i$ for every $i\in[r]$, with $\bigcup_{i=1}^r V(P_i)=V(D)$, where $\boldsymbol{[r]}=\{1,\ldots,r\}$. For a family $\mathcal F$ of paths let $\boldsymbol{V(\mathcal F)}=\bigcup_{P\in\mathcal F}V(P)$. For a vertex weight function $\omega$, let $\boldsymbol{\omega(X)}=\sum_{v\in X}\omega(v)$ for $X\subseteq V(D)$.

Guo~\cite{Guo} proved the following theorem.
\begin{theorem}\label{guo}
For every integer $s\ge2$, every $(3s-2)$-strong semicomplete digraph contains an $s$-strong spanning tournament.
\end{theorem}

The spanning linkage theorem of Thomassen~\cite{Th} was strengthened by Pokrovskiy~\cite[Theorem~1.5]{P} as follows.
\begin{theorem}\label{pok}
There exists an absolute integer $c\ge2$ such that, for every positive integer $r$, every $cr$-strong tournament has a spanning linkage for any $r$ prescribed ordered pairs of distinct vertices with all $2r$ ends distinct.
\end{theorem}

The following classical result is due to Ford and Fulkerson~\cite{FF}.
\begin{theorem}\label{flow}
In a network with nonnegative integral capacities, the maximum value of an integral flow equals the minimum capacity of a cut separating the source and sink. For polynomially bounded capacities such a flow and cut can be found in polynomial time.
\end{theorem}

\section{Proof of Theorem~\ref{main}}\label{sec:context}
\subsection{Sketch of the proof}
Let $W\subseteq V(D)$ be a nonempty set such that $D-W$ is semicomplete and $|W|=O(k+1)$. First find a suitable superdigraph $G$ of $D$ by adding arcs in highly connected induced subdigraphs of $D-W$. Lemma~\ref{completion} guarantees that Hamiltonicity is preserved. Next construct a sequence $\varnothing=P_0,\ldots,P_d=V(D)\setminus W$ in which consecutive sets differ by one vertex. Lemma~\ref{scan} bounds the number of missing arcs across each such set. By Lemma~\ref{cut}, a cycle meeting $W$ that has too many maximal subpaths in $P_i$ can be replaced by a cycle on the same vertices with one fewer such subpath.

These lemmas allow us to construct, iteratively over the sequence, families of disjoint paths covering $P_i$ with at most $O(k+1)$ paths. Only one family is needed for each set of ordered pairs of ends, by Lemma~\ref{ext}. When $P_i=V(D)\setminus W$, a bipartite matching determines whether a retained family can be joined through $W$ to form a Hamilton cycle of $G$. Finally, repeated arc deletion and contraction in $D$ recover a Hamilton cycle of $D$ whenever $G$ is Hamiltonian. For a related argument replacing arcs of a spanning closed trail while preserving the heads of those arcs, see Chen and Lin~\cite{CL}.

\subsection{Auxiliary lemmas}
Throughout this subsection, let $k\ge1$ be an integer, let $D$ be a digraph and let $W\subseteq V(D)$ with $1\le |W|\le k$ such that $D-W$ is semicomplete. Set $T=V(D)\setminus W$ and let $h=3c(k+1)-1$, where $c$ is the constant in Theorem~\ref{pok}.

\begin{lemma}\label{merge}
Let $R,S$ be disjoint paths in a semicomplete digraph $D$. Then $D$ contains a path $P$ with $V(P)=V(R)\cup V(S)$ which preserves the order of the vertices of $R$ and of $S$. If $x_Rx_S\in A(D)$, we may require $x_P=x_R$; if $y_Ry_S\in A(D)$, we may instead require $y_P=y_S$.
\end{lemma}
\begin{proof}
By semicompleteness, we may assume that $x_Rx_S\in A(D)$. Proceed by induction on $|V(R)\cup V(S)|$. If $|V(R)|=1$, take $P=x_RS$. Otherwise let $x$ be the successor of $x_R$ on $R$. By induction, $D$ contains a path $P'$ on $V(R-x_R)\cup V(S)$ preserving both orders, so $x_{P'}\in\{x,x_S\}$. As $x_Rx,x_Rx_S\in A(D)$, the path $P=x_RP'$ satisfies the first assertion. The assertion for the terminal vertex follows by reversing all arcs of $D$ and applying the first assertion to the reversed paths.
\end{proof}

A path satisfying the conclusion of Lemma~\ref{merge} is a \textbf{merge} of $R$ and $S$. Fix an ordering of $V(D)$. When $y_Ry_S\in A(H)$ for disjoint paths $R,S$ in a semicomplete digraph $H$, let $\boldsymbol{J_H(R,S)}$ denote a merge given by the constructive proof of Lemma~\ref{merge} with terminal vertex $y_S$, making every choice according to the fixed ordering.

Let $U\subseteq T$ and let $D^+$ be obtained from $D$ by adding arcs with both ends in $U$. Let $C$ be a cycle of $D^+$ containing $W$ and an added arc. We associate a union of disjoint paths with $C$ as follows. If $a,a'\in V(C)\cap U$ are consecutive in the cyclic order of $C$ restricted to $U$ and the $(a,a')$-subpath of $C$ has at least one internal vertex, write this subpath as $aRa'$ and introduce an arc $aa'$ labelled by $R$. Call $aa'$ \textbf{marked} if $V(R)\cap W\ne\varnothing$. These auxiliary arcs form a \textbf{path forest} on $U$, since at least one arc of $C$ within $U$ is omitted. The sets $V(R)$ of all labels partition $V(C)\setminus U$. Thus the number $b$ of marked arcs satisfies $1\le b\le |W|\le k$.

Fix an added arc of $C$ and enumerate the marked arcs along $C$ starting immediately after that arc. A path forest \textbf{preserves the order} if the nontrivial components can be ordered so that traversing them in turn gives this sequence of marked arcs.

\begin{lemma}\label{reduce}
There exists a path forest on $U$ with the same marked arcs and labels as the original forest, such that the labels are disjoint paths in $D-U$ with vertex sets partitioning $V(C)\setminus U$. For each arc $aa'$ with label $R$, $ax_R,y_Ra'\in A(D)$. Let $q$ be the number of arcs and $r$ the number of nontrivial components of the forest. We may require $1\le r\le b+1$ and either of the following:
\begin{itemize}
\item[(i)] $q\le b+2$.
\item[(ii)] The forest preserves the order and $q\le3b-2r+4$.
\end{itemize}
\end{lemma}
\begin{proof}
Choose a forest with as few arcs as possible among the forests satisfying the required conditions on the marked arcs, labels and arcs of $D$, with order preservation also required for (ii). The forest obtained from $C$ satisfies those conditions.

Let $a_1b_1,a_2b_2$ be two unmarked arcs with labels $R_1,R_2$, respectively. As $V(R_1)\cup V(R_2)\subseteq T\setminus U$, apply Lemma~\ref{merge} to $R_1,R_2$. If the resulting merge $R$ has $x_R=x_{R_i}$ and $y_R=y_{R_j}$ for $i,j\in[2]$, replace $a_1b_1,a_2b_2$ by $a_ib_j$ labelled by $R$. The arcs $a_ix_R$ and $y_Rb_j$ belong to $D$. After deletion, $a_i$ has out-degree zero and $b_j$ has in-degree zero in the forest. Hence adding $a_ib_j$ yields a path forest unless there remains a $(b_j,a_i)$-path, possibly of length zero.

\begin{claim}\label{triple}
In (i) every component has at most two unmarked arcs. In (ii) no component has three consecutive unmarked arcs.
\end{claim}
\begin{proof}[Proof of Claim~\ref{triple}]
Suppose to the contrary that a component contains three unmarked arcs $a_1b_1,a_2b_2,a_3b_3$ in this order (consecutive in (ii)). Let $R_i$ be the label of $a_ib_i$ for each $i\in[3]$. For $i\in[2]$, replace $R_i,R_{i+1}$ by a merge given by Lemma~\ref{merge}. Among the four possible new arcs, only $a_{i+1}b_i$ can form a cycle (or a loop). In (ii), the two deleted arcs contain no mark between them, so in each of the other cases we can retain the order of the marks by listing the path containing the prefix before the path containing the suffix if these paths are distinct. Minimality implies that every such merge starts at $x_{R_{i+1}}$ and ends at $y_{R_i}$.

Let $R$ be a merge of $R_1,R_2$. If $x_{R_2}x_{R_3}\in A(D)$, Lemma~\ref{merge} gives a merge of $R_2,R_3$ with initial vertex $x_{R_2}$, a contradiction. Thus $x_{R_3}x_{R_2}\in A(D)$, and $x_{R_3}x_R\in A(D)$. By Lemma~\ref{merge}, there is a merge $R'$ of $R_3,R$ starting at $x_{R_3}$ with $y_{R'}\in\{y_{R_3},y_{R_1}\}$. Delete the three unmarked arcs and add $a_3b_3$ if $y_{R'}=y_{R_3}$, or $a_3b_1$ otherwise, with label $R'$. There is no $(b_1,a_3)$-path after deleting $a_2b_2$, so the new arc cannot form a cycle. In (ii), $b_1=a_2$ and $a_3=b_2$ are isolated after the deletions; thus $a_3b_1$ forms a component containing no mark (Figure~\ref{fig:three}). The order of all marks is preserved by listing the unchanged prefix before the suffix. In both cases the number of arcs decreases by two, contrary to minimality.
\end{proof}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=stealth,every node/.style={font=\small}]
\foreach \shift in {0,7}{
 \begin{scope}[xshift=\shift cm]
 \foreach \i/\name in {0/a_1,1/b_1,2/a_3,3/b_3}{
  \fill (1.46*\i,0) circle (1.85pt) node[below=3pt] {$\name$};}
 \draw[->,dashed] (-.70,0)--(-.08,0);
 \draw[->,dashed] (4.46,0)--(5.08,0);
 \end{scope}}
\foreach \i/\j in {0/1,1/2,2/3}
 \draw[->,thick] (1.46*\i+.07,0)--node[above=2pt] {$R_{\j}$} (1.46*\j-.07,0);
\draw[->,very thick,black] (9.84,0)--node[above=2pt] {$R'$} (8.54,0);
\end{tikzpicture}
\caption{Three consecutive unmarked arcs with $b_1=a_2$ and $a_3=b_2$.
The new label $R'$ starts at $x_{R_3}$ and ends at $y_{R_1}$.
The dashed arcs, if present, belong to the unchanged prefix and suffix.}
\label{fig:three}
\end{figure}

In (i), if two unmarked arcs belong to different components, merging the two labels yields a forest with one fewer arc, contrary to minimality. Thus all unmarked arcs lie in one component, and Claim~\ref{triple} gives $q\le b+2$. At most one nontrivial component contains no marked arc, so $r\le b+1$.

In (ii), if two components start with unmarked arcs, deleting the two initial arcs isolates their tails. Merging the two labels and adding the new arc extends one of the two remaining paths at the initial vertex. No mark changes position relative to another mark. This contradicts minimality. By reversing the argument at the terminal vertices, at most one component ends with an unmarked arc. Hence at most one nontrivial component has no marked arc and $r\le b+1$.

A component with $j$ marked arcs has $j+1$ intervals of unmarked arcs, allowing empty intervals. The $r$ nontrivial components have $b+r$ such intervals in total. At least $r-1$ initial intervals and at least $r-1$ terminal intervals are empty. These empty intervals are distinct: an initial interval equals the terminal interval only in a component without marks, in which case the interval is nonempty. By Claim~\ref{triple}, each nonempty interval has at most two arcs. Therefore $q\le b+2(b+r-2(r-1))=3b-2r+4$.
\end{proof}

\begin{lemma}\label{completion}
Suppose $U\subseteq T$ and $D[U]$ is $h$-strong. Let $D^+$ be obtained from $D$ by adding all missing arcs with both ends in $U$. For every cycle $C$ of $D^+$ containing $W$, there is a cycle $C'$ of $D$ with $V(C)\subseteq V(C')$ such that the vertices of $W$ occur in the same cyclic order on $C'$ and on $C$. In particular, $D$ is Hamiltonian if and only if $D^+$ is Hamiltonian.
\end{lemma}
\begin{proof}
If $A(C)\subseteq A(D)$, take $C'=C$. Otherwise apply Lemma~\ref{reduce}(ii). Let $L_1,\ldots,L_r$ be the paths of $D$ obtained from the $r$ nontrivial components of the resulting path forest by replacing each auxiliary arc $aa'$ labelled by $R$ with $aRa'$, in the prescribed order of the components. The paths are disjoint and $V(C)\setminus U\subseteq\bigcup_{i=1}^r V(L_i)$. Write $u_i=x_{L_i}$ and $v_i=y_{L_i}$ for every $i\in[r]$, and let $Z=\bigcup_{i=1}^r(V(L_i)\cap U)\setminus\{u_1,v_1,\ldots,u_r,v_r\}$. A component with $j$ arcs has $j-1$ internal vertices in $U$. By Lemma~\ref{reduce}(ii), $|Z|=q-r\le3(k+1-r)+1$ and $r\le b+1\le k+1$. Hence
\[
 h-|Z|\ge 3cr-2+3(c-1)(k+1-r)\ge3cr-2.
\]
As $D[U]$ is $h$-strong, $D[U\setminus Z]$ is $(3cr-2)$-strong. By Theorem~\ref{guo}, $D[U\setminus Z]$ contains a $cr$-strong spanning tournament. Set $u_{r+1}=u_1$. By Theorem~\ref{pok}, there exist disjoint $(v_i,u_{i+1})$-paths $K_i$ for every $i\in[r]$ in $D[U\setminus Z]$ such that $\bigcup_{i=1}^r V(K_i)=U\setminus Z$. All $2r$ prescribed ends are distinct, and no internal vertex of any $K_i$ lies on a path $L_j$. Thus $C'=L_1K_1\cdots L_rK_r$ is a cycle of $D$ with $V(C')=U\cup V(C)$. The marked labels are unchanged and occur in the same cyclic order on $C$ and $C'$, so the cyclic order of $W$ is preserved.
\end{proof}

\textbf{A decomposition of $D[T]$.}
Construct a rooted binary tree with root $T$. A node $U$ is a leaf if $|U|\le h$ or $D[U]$ is $h$-strong. Otherwise choose $S\subseteq U$ with $|S|<h$ such that $D[U\setminus S]$ is not strong. Let $A$ be the vertex set of a terminal strong component of $D[U\setminus S]$ and let $B=U\setminus(A\cup S)$. Both $A$ and $B$ are nonempty, and semicompleteness gives $yx\in A(D)$ for every $(y,x)\in B\times A$. Let $A\cup S$ and $S\cup B$ be the children of $U$.

To find $S$ in polynomial time, consider every ordered pair of distinct vertices $x,y\in U$ with $xy\notin A(D)$. Split every vertex of $D[U]-\{x,y\}$ into two copies joined by an arc of capacity one; arcs entering the original vertex enter the first copy and arcs leaving the original vertex leave the second copy. Assign capacity $|U|+1$ to each original arc. By Theorem~\ref{flow}, a minimum $(x,y)$-cut of capacity less than $h$ can be found in polynomial time if one exists; the cut consists only of splitting arcs and the corresponding vertices form $S$. Conversely, if $D[U\setminus S]$ is not strong, then some $x,y\in U\setminus S$ have no $(x,y)$-path in $D[U\setminus S]$, and the corresponding network has an $(x,y)$-cut of capacity at most $|S|$. Thus the termination condition at a node can also be determined in polynomial time.

Define $\phi(U)=\max\{0,|U|-h\}$. For each internal node $U$, $\phi(A\cup S)+\phi(S\cup B)\le\phi(U)-1$. Indeed, if both terms are positive, their sum equals $\phi(U)-h+|S|$; otherwise the nonzero term is at most $\phi(U)-1$ as both children are proper subsets of $U$. Summing over the internal nodes gives at most $\phi(T)\le |T|$ internal nodes. Thus the construction of the tree takes polynomial time.

Let $\boldsymbol{G_h}=G_h(D,W)$ be obtained from $D$ by adding all missing arcs within each leaf of order greater than $h$, one leaf at a time. Applying Lemma~\ref{completion} in reverse order to these leaves shows that every cycle of $G_h$ containing $W$ can be replaced by a cycle of $D$ containing all vertices of the original cycle and preserving the cyclic order of $W$. Indeed, each such leaf induces an $h$-strong subdigraph before the addition of arcs, and adding arcs does not decrease connectivity.

For each node $U$, construct a sequence of subsets of $U$ as follows. If $U$ is a leaf, add the vertices of $U$ successively to the empty set. At an internal node, take the sequence for $A\cup S$, then delete the vertices of $S$ one at a time to obtain $A$, and take the sequence for $S\cup B$ with $A$ adjoined to each set. Count the common set at a junction once. At the root this gives a sequence
\begin{equation}\label{eq:sequence}
 \varnothing=P_0,\ldots,P_d=T,\qquad |P_i\triangle P_{i+1}|=1\quad\text{for every }0\le i<d.
\end{equation}
There are $\sum|S|$ deletions, the sum over the internal nodes, and $|T|+\sum|S|$ additions. Hence $d=|T|+2\sum |S|=O(hn)$, where $n=|V(D)|$.

For disjoint sets $X,Y\subseteq T$, define $\boldsymbol{\mu(Y,X)}=|\{(y,x)\in Y\times X:yx\notin A(G_h)\}|$.

\begin{lemma}\label{scan}
For each set $P$ of the sequence \eqref{eq:sequence},
\[
 \mu(Y,X)\le h(|X|+|Y|)\qquad\text{for every }X\subseteq P,\ Y\subseteq T\setminus P.
\]
\end{lemma}
\begin{proof}
Proceed by induction over the rooted tree, with $U$ in place of $T$. For a leaf $U$ with $|U|\le h$, $\mu(Y,X)\le |X||Y|\le h|Y|$; for any other leaf, $\mu(Y,X)=0$. Suppose $U$ is an internal node. All arcs from $B$ to $A$ belong to $G_h$. If $P$ occurs in the sequence for $A\cup S$, apply induction to $X$ and $Y\setminus B$; vertices of $Y\cap B$ dominate $X\setminus S$. If $P$ occurs in the sequence for $S\cup B$ with $A$ adjoined, apply induction to $X\setminus A$ and $Y$; vertices of $Y\setminus S$ dominate $X\cap A$. The respective bounds are
\[
\begin{aligned}
 \mu(Y,X)&\le h(|X|+|Y\setminus B|)+|S||Y\cap B|\le h(|X|+|Y|),\\
 \mu(Y,X)&\le h(|X\setminus A|+|Y|)+|S||X\cap A|\le h(|X|+|Y|).
\end{aligned}
\]
While the vertices of $S$ are deleted, every missing arc from $Y$ to $X$ has an end in $S$. Therefore $\mu(Y,X)\le |S|(|X|+|Y|)\le h(|X|+|Y|)$.
\end{proof}

\begin{lemma}\label{join}
Let $f\ge0$ be an integer and let $\mathcal R$ be a family of $a\ge4f+2$ disjoint paths in a digraph $D$. Suppose that
\[
\begin{aligned}
 |\{S\in\mathcal R\setminus\{R\}:y_Rx_S\notin A(D)\}|&\le f,\\
 |\{S\in\mathcal R\setminus\{R\}:y_Sx_R\notin A(D)\}|&\le f
 \qquad\text{for every }R\in\mathcal R.
\end{aligned}
\]
Then $D$ contains a cycle formed by the paths of $\mathcal R$ and arcs joining terminal vertices to initial vertices of these paths. We may prescribe the cyclic order of any set of at most $f$ paths.
\end{lemma}
\begin{proof}
Let $H$ be the digraph with $V(H)=\mathcal R$ and $RS\in A(H)$ if and only if $R\ne S$ and $y_Rx_S\in A(D)$. Then every vertex of $H$ has both in-degree and out-degree at least $a-1-f$.

Let $b\le f$ be the number of prescribed vertices of $H$. If $b\ge2$, join each two consecutive prescribed vertices in the prescribed linear order by a path of length two. The internal vertices can be chosen distinct and outside the prescribed set: at each choice, at most $b-2$ internal vertices have been chosen and at most $2f$ vertices outside the prescribed set fail to have both required arcs. Thus there are at least $a-b-(b-2)-2f\ge4$ choices. If $b=1$, start with the prescribed vertex, and if $b=0$, start with any vertex of $H$.

The resulting path has order $\max\{1,2b-1\}\le2f+1$. Extend this path at the terminal vertex until the order is $2f+1$. Each extension is possible because at least $a-2f>f$ vertices remain outside the path before the extension. As at least $2f+1$ vertices are outside the extended path and at most $2f$ of them fail to have both arcs required to close the path into a cycle, we obtain a cycle of order $2f+2$. Let $v$ be a vertex outside the cycle. At most $2f$ arcs $xy$ of the cycle fail to satisfy $xv,vy\in A(H)$. Thus $v$ can be inserted between two consecutive vertices of the cycle. Repeat until the cycle is Hamiltonian. The cyclic order of all prescribed vertices is preserved. Replacing every vertex $R$ of the resulting Hamilton cycle of $H$ by the path $R$ gives the desired cycle of $D$.
\end{proof}

For a cycle $C$ with a vertex outside $P$, let $\boldsymbol{\mathcal P_P(C)}$ be the family of maximal subpaths of $C$ contained in $P$. A single vertex may form such a path. Set $\ell=32h+2k+1$.

\begin{lemma}\label{cut}
Let $P$ be a set of the sequence \eqref{eq:sequence} and let $C$ be a cycle of $G_h$ containing $W$. If $|\mathcal P_P(C)|>\ell$, then there exist distinct paths $R,S\in\mathcal P_P(C)$ with $y_Ry_S\in A(G_h)$ and a cycle $C'$ of $G_h$ such that $V(C')=V(C)$, $W$ occurs in the same cyclic order on $C'$ and on $C$, and
\begin{equation}\label{eq:one}
 \mathcal P_P(C')=(\mathcal P_P(C)\setminus\{R,S\})\cup\{J_{G_h}(R,S)\}.
\end{equation}
\end{lemma}
\begin{proof}
Let $Q=T\setminus P$. Let $m$ be the number of arcs of $C$ from $Q$ to $P$. Each path of $\mathcal P_P(C)$ is preceded on $C$ by an arc from $Q\cup W$ to $P$. At most $k$ such arcs have tails in $W$. Therefore $m\ge|\mathcal P_P(C)|-k\ge32h+k+2$. Set $f=\lfloor m/8\rfloor$.

Let $M$ be the set of arcs of $C$ from $Q$ to $P$. At each stage of the following deletion procedure, let $Y$ and $X$ be the sets of tails and heads of $M$, respectively. If there exists $yx\in M$ such that $|X\setminus N^+_{G_h}(y)|>f$ or $|Y\setminus N^-_{G_h}(x)|>f$, delete $yx$ from $M$ (not from $C$). Both ends are removed from $Y$ and $X$, respectively, because the arcs of $M$ have distinct heads and distinct tails. The number $\mu(Y,X)$ decreases by at least $f+1$. Initially $\mu(Y,X)\le2hm$ by Lemma~\ref{scan}. Thus, denoting by $t$ the number of deleted arcs when the procedure terminates, we have
\begin{equation}\label{eq:prune}
 t(f+1)\le2hm,\qquad t<16h.
\end{equation}
Delete the remaining $m-t$ arcs of $M$ from $C$. Every resulting path has initial vertex in $X$ and terminal vertex in $Y$. At most $k$ paths contain a vertex of $W$ and at most $t$ paths contain an arc from $Q$ to $P$. By \eqref{eq:prune}, at least $m-2t-k\ge32h+k+2-2(16h-1)-k=4$ paths satisfy neither property. Each such path contains exactly one arc from $P$ to $Q$. Choose four of these paths and write them as $R_iS_i$ for every $i\in[4]$, where $R_i\in\mathcal P_P(C)$ and $S_i$ lies in $G_h[Q]$. Set $p_i=y_{R_i}$ and $q_i=x_{S_i}$ for every $i\in[4]$.

The vertices $q_1,\ldots,q_4$ induce a semicomplete digraph. There is a vertex $q_\alpha$ dominating two of the other vertices, say $q_i$ and $q_j$. By interchanging $i,j$ if necessary, we have $p_ip_j\in A(G_h)$. Let $R'=J_{G_h}(R_i,R_j)$, and let $S'$ be a merge of $S_\alpha,S_i$ with $x_{S'}=q_\alpha$, given by Lemma~\ref{merge}. Replace the three paths $R_iS_i,R_jS_j,R_\alpha S_\alpha$ by $R'S_j,R_\alpha S'$ (see Figure~\ref{fig:cut}). The arcs $p_jq_j$ and $p_\alpha q_\alpha$ are retained because $y_{R'}=p_j$ and $x_{S'}=q_\alpha$. The two new paths are disjoint, their vertex sets partition the vertices of the three replaced paths, and both new paths start in $X$ and end in $Y$.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=stealth,every node/.style={font=\small},
 sub/.style={draw=black,fill=white,minimum width=1.6cm,minimum height=.53cm,inner sep=0pt}]
\foreach \z in {0,7.55}{
 \node at (\z+.8,.8) {$P$};
 \node at (\z+4.25,.8) {$Q$};
 \draw[black!40,densely dashed] (\z+2.525,1.02)--(\z+2.525,-2.28);}
\foreach \idxx/\ypos in {j/0,i/-1,\alpha/-2}{
 \node[sub] at (.8,\ypos) {$R_{\idxx}$};
 \node[sub] at (4.25,\ypos) {$S_{\idxx}$};
 \fill (1.6,\ypos) circle(1.6pt) node[above right] {$p_{\idxx}$};
 \fill (3.45,\ypos) circle(1.6pt) node[above left] {$q_{\idxx}$};}
\draw[->] (1.6,-1)--(3.39,-1);
\draw[->,densely dashed] (1.6,-.92)--(1.6,-.08);
\draw[->,densely dashed] (3.45,-1.92)--(3.45,-1.08);
\foreach \idxx/\ypos/\z/\yypos in {j/0/7.55/-.4,\alpha/-2/7.55/-1.60}{
 \draw[->,very thick,black] (1.6,\ypos)--(3.39,\ypos);
 \draw[->,very thick,black] (\z+1.6,\yypos)--(\z+3.39,\yypos);
 \fill (\z+1.6,\yypos) circle(1.6pt) node[above right] {$p_{\idxx}$};
 \fill (\z+3.45,\yypos) circle(1.6pt) node[above left] {$q_{\idxx}$};}
\node[sub] at (8.35,-.4) {$R'$};
\node[sub] at (11.8,-.4) {$S_j$};
\node[sub] at (8.35,-1.6) {$R_{\alpha}$};
\node[sub] at (11.8,-1.6) {$S'$};
\node at (6.3,-1) {$\Longrightarrow$};
\end{tikzpicture}
\caption{The dashed arcs $p_ip_j,q_\alpha q_i$ let us prescribe the
terminal vertex $p_j$ of $R'$ and the initial vertex $q_\alpha$ of $S'$.
We retain $p_jq_j,p_\alpha q_\alpha$ (thick) and omit $p_iq_i$.}
\label{fig:cut}
\end{figure}

There are now $m-t-1$ disjoint paths. By \eqref{eq:prune} and $m\ge32h+k+2$,
\[
 m-t-1\ge m-16h>m/2+1\ge4f+1.
\]
Each vertex of $Y$ dominates all but at most $f$ vertices of $X$, and each vertex of $X$ is dominated by all but at most $f$ vertices of $Y$, by the choice of $M$ at termination. These inequalities hold for the subsets of ends of the new paths. As $m-t-1\ge4f+2$ and at most $k\le h\le f$ paths meet $W$, Lemma~\ref{join} yields a cycle $C'$ on $V(C)$ preserving the cyclic order of the paths meeting $W$. None of these paths was modified. All arcs used to link the new paths go from $Q$ to $P$, and the only change among maximal subpaths in $P$ is the replacement of $R_i,R_j$ by $R'$. This gives \eqref{eq:one} for $R=R_i$ and $S=R_j$.
\end{proof}

From now on write $G=G_h(D,W)$. For a family $\mathcal F$ of disjoint paths of $G[P]$, define the set of \textbf{end pairs} by $\boldsymbol{\pi(\mathcal F)}=\{(x_R,y_R):R\in\mathcal F\}$.

\begin{lemma}\label{ext}
Let $P\subseteq V(G)$ and let $C$ be a cycle of $G$ with $V(C)\setminus P\ne\varnothing$. Let $\mathcal F$ be a family of disjoint paths of $G[P]$ such that $\pi(\mathcal F)=\pi(\mathcal P_P(C))$. Then $G$ has a cycle $C'$ with $\mathcal P_P(C')=\mathcal F$, $V(C')=(V(C)\setminus P)\cup V(\mathcal F)$, and
\[
 \{xy\in A(C'): \{x,y\}\not\subseteq P\}
 =\{xy\in A(C): \{x,y\}\not\subseteq P\}.
\]
The vertices of $V(C)\setminus P$ occur in the same cyclic order on $C'$ and on $C$.
\end{lemma}
\begin{proof}
For every $R\in\mathcal P_P(C)$, replace $R$ on $C$ by the unique path of $\mathcal F$ with end pair $(x_R,y_R)$. As the paths of $\mathcal F$ are disjoint and contained in $P$, the arcs joining these paths to $V(C)\setminus P$ are unchanged. The replacement gives one cycle with the required properties.
\end{proof}

\textbf{Construction of path families.}
Let $\mathcal A_0=\{\varnothing\}$. For $0\le i\le d$ we construct a collection $\mathcal A_i$ of families of at most $\ell$ disjoint paths spanning $G[P_i]$, where the sequence $P_0,\ldots,P_d$ is defined in \eqref{eq:sequence}. We keep the paths and not only their end pairs because deleting an internal vertex may change the end pairs.

Suppose $\mathcal A_i$ has been constructed for some $i<d$. Apply the following operations to every $\mathcal F\in\mathcal A_i$.

\begin{itemize}
\item[(i)] If $P_{i+1}=P_i\cup\{v\}$, form all families of the following types: add the one-vertex path $v$; extend a path $R\in\mathcal F$ at the initial or terminal vertex by $v$; or replace distinct paths $R,S\in\mathcal F$ by $RvS$ if $y_Rv,vx_S\in A(G)$. Only extensions using arcs of $G$ are allowed.
\item[(ii)] If $P_{i+1}=P_i\setminus\{v\}$, delete $v$ and all path arcs incident with $v$, retaining each nonempty resulting path.
\end{itemize}
Each operation yields at most $\ell+1$ paths. From every family of $\ell+1$ paths, form one family for each ordered pair $(R,S)$ of distinct paths with $y_Ry_S\in A(G)$ by replacing $R,S$ by $J_G(R,S)$. A pair exists by semicompleteness of $G[P_{i+1}]$. Leave all families with at most $\ell$ paths unchanged. Set $\mathcal A_{i+1}$ to consist of exactly one resulting family for each distinct set of end pairs.

\begin{lemma}\label{invariant}
Every family $\mathcal F\in\mathcal A_i$ consists of at most $\ell$ disjoint paths with $V(\mathcal F)=P_i$ for each $0\le i\le d$. For every cyclic order $\sigma$ of $W$, if $G$ has a $(W,\sigma)$-ordered Hamilton cycle, then for each $0\le i\le d$ there is a $(W,\sigma)$-ordered Hamilton cycle $C_i$ of $G$ with $\mathcal P_{P_i}(C_i)\in\mathcal A_i$.
\end{lemma}
\begin{proof}
The first assertion follows from the construction. For the second assertion proceed by induction on $i$. When $i=0$, $\mathcal P_{P_0}(C)=\varnothing$ for any Hamilton cycle $C$. Suppose there is such a cycle $C_i$ with $\mathcal P_{P_i}(C_i)\in\mathcal A_i$. If $P_{i+1}=P_i\setminus\{v\}$, operation (ii) produces $\mathcal P_{P_{i+1}}(C_i)$. If $P_{i+1}=P_i\cup\{v\}$, the predecessor and successor of $v$ on $C_i$ determine which of the three constructions in (i) produces $\mathcal P_{P_{i+1}}(C_i)$. If both belong to $P_i$, they cannot be the ends of the same path, since $W\ne\varnothing$ and $W\cap P_{i+1}=\varnothing$. Hence both cases yield $\mathcal P_{P_{i+1}}(C_i)$.

If the resulting family has $\ell+1$ paths, Lemma~\ref{cut} gives a Hamilton cycle $C$ preserving the cyclic order of $W$ whose restriction to $P_{i+1}$ is one of the families formed by merging two paths. Otherwise take $C=C_i$. Let $\mathcal F\in\mathcal A_{i+1}$ satisfy $\pi(\mathcal F)=\pi(\mathcal P_{P_{i+1}}(C))$. By Lemma~\ref{ext}, replacing $\mathcal P_{P_{i+1}}(C)$ by $\mathcal F$ yields a Hamilton cycle $C_{i+1}$ with the required properties.
\end{proof}

\begin{lemma}\label{matching}
Let $\sigma=(w_1,\ldots,w_s)$ be a cyclic order of $W$, with $w_{s+1}=w_1$, and let $\mathcal F$ be a family of $p$ disjoint paths of $G[T]$. There is a $(W,\sigma)$-ordered cycle $C$ with $\mathcal P_T(C)=\mathcal F$ if and only if $p\le s$ and the following bipartite graph has a perfect matching. Take the two parts $[s]$ and $\mathcal F\cup Z_0$, where $Z_0$ is a set of $s-p$ new vertices. For every $i\in[s]$, join $i$ to each path $R\in\mathcal F$ with $w_ix_R,y_Rw_{i+1}\in A(G)$ and to each vertex of $Z_0$ if $w_iw_{i+1}\in A(G)$.
\end{lemma}
\begin{proof}
If $C$ is such a cycle, the $(w_i,w_{i+1})$-subpath of $C$ has either no internal vertex or a path of $\mathcal F$ as the set of internal vertices, for every $i\in[s]$. Each path occurs exactly once, so $p\le s$. Match $i$ to the corresponding path if the subpath has internal vertices and match the remaining indices bijectively to $Z_0$. Conversely, a perfect matching specifies whether to use $w_iRw_{i+1}$ for a path $R$ or the arc $w_iw_{i+1}$ for each $i\in[s]$. Their union is a cycle on $W\cup V(\mathcal F)$ with $\mathcal P_T(C)=\mathcal F$. For $s=1$ the absence of loops ensures $p=1$.
\end{proof}

By Theorem~\ref{flow}, the existence of a perfect matching in the graph of Lemma~\ref{matching} can be determined in polynomial time (direct the edges from the first part to the second part and assign unit capacities to the arcs and to the arcs from a source and to a sink). Lemmas~\ref{invariant} and~\ref{matching} imply that $G$ is Hamiltonian if and only if some $\mathcal F\in\mathcal A_d$ and some cyclic order of $W$ yield a perfect matching. With one vertex of $W$ fixed as the first vertex, there are at most $(|W|-1)!\le n^{k-1}$ cyclic orders.

\subsection{Proof of Theorem~\ref{main}}\label{sec:recovery}
\begin{proof}[Proof of Theorem~\ref{main}]
Let $D$ and $k$ be as in Theorem~\ref{main}. Form a graph on $V(D)$ by joining two vertices if they are nonadjacent in $D$. Every edge of the graph has an end in a set of at most $k$ vertices by hypothesis. Let $M$ be a maximal matching of this graph and let $W$ consist of the ends of $M$. Thus $|M|\le k$, $|W|\le2k$ and $D-W$ is semicomplete, by the maximality of $M$. If $W=\varnothing$, add any vertex to $W$. Hence $1\le |W|\le\max\{1,2k\}$. Apply the construction in Subsection~3.2 with $\max\{1,2k\}$ in place of $k$.

\textbf{Step 1. Initial construction.}
For a digraph $H$ and a nonempty set $W_H\subseteq V(H)$ of size at most $\max\{1,2k\}$ for which $H-W_H$ is semicomplete, construct $G_h(H,W_H)$ and the path families $\mathcal A_i$ as in \eqref{eq:sequence} and Lemma~\ref{invariant}. By Lemmas~\ref{completion}, \ref{invariant} and~\ref{matching}, $H$ is Hamiltonian if and only if a family in the final collection admits a perfect matching in the graph of Lemma~\ref{matching} for some cyclic order of $W_H$.

Start with $H=D$ and $W_H=W$. If no such perfect matching exists, then $D$ is not Hamiltonian. Otherwise $H$ is Hamiltonian; maintain this property and the conditions on $W_H$ throughout Steps 2 and 3.

\textbf{Step 2. Deleting arcs.}
If $|V(H)|=2$, proceed to Step 4. Otherwise fix $w\in W_H$. Let $F$ be the set of arcs of $H$ leaving $w$. As $H$ is Hamiltonian, $F\ne\varnothing$. If $|F|\ge2$, partition $F$ into two nonempty sets $F_1,F_2$ whose sizes differ by at most one. One of $H-F_1,H-F_2$ is Hamiltonian: each Hamilton cycle of $H$ contains exactly one arc of $F$. Determine Hamiltonicity of these two digraphs by Step 1, and replace $H$ by a Hamiltonian one. The subdigraph $H-W_H$ is unchanged. Repeat Step 2 at $w$ until exactly one arc $wu$ leaves $w$; at each repetition the number of remaining arcs leaving $w$ is at most $\lceil |F|/2\rceil$. This requires at most $\lceil\log_2 n\rceil$ repetitions.

\textbf{Step 3. Contracting an arc.}
Contract $wu$ to a vertex $z$ and let $H'$ be the digraph obtained by retaining all arcs of $H$ between vertices outside $\{w,u\}$ and using the following arcs incident with $z$:
\begin{equation}\label{contract}
 \begin{aligned}
 vz\in A(H')&\Longleftrightarrow vw\in A(H),\qquad
 zv\in A(H')\Longleftrightarrow uv\in A(H)\\
 &\hspace{2em}\text{for every }v\in V(H)\setminus\{w,u\}.
 \end{aligned}
\end{equation}
Every Hamilton cycle of $H$ uses $wu$, so \eqref{contract} gives a correspondence between Hamilton cycles of $H$ and of $H'$ by contracting $wu$ or replacing $z$ by $wu$. In particular $H'$ is Hamiltonian. Define $W_{H'}=(W_H\setminus\{w,u\})\cup\{z\}$. Then $1\le|W_{H'}|\le|W_H|$ and $H'-W_{H'}$ is an induced subdigraph of the semicomplete digraph $H-W_H$. Replace $(H,W_H)$ by $(H',W_{H'})$ and return to Step 2. Each contraction reduces $|V(H)|$ by one, so after at most $n-2$ contractions Step 2 reaches a digraph of order two.

\textbf{Step 4. Obtaining a Hamilton cycle of $D$.}
By the invariant that $H$ is Hamiltonian, the final digraph $H$ contains the directed cycle of length two. Expanding each contracted vertex in reverse order according to \eqref{contract} gives a Hamilton cycle of $D$. All arcs of the resulting cycle belong to $D$, as all deletions were made in subdigraphs of $D$ or their contractions.

\textbf{Time complexity.}
The initial maximal matching can be found greedily in $O(n^2)$ time. Each application of Step 1 constructs a binary tree with at most $n$ internal nodes, with each separation found using polynomially many maximum-flow computations on networks of polynomial size and capacity. The sequence \eqref{eq:sequence} has $O(hn)$ changes. At each stage the number of distinct sets of end pairs is at most $\sum_{j=0}^{\ell}n^{2j}$, and each retained family gives $O((\ell+1)^2)$ extensions or deletions and at most $O((\ell+1)^2)$ merges per resulting family. Each merge is obtained by the induction in Lemma~\ref{merge} in polynomial time, and equality of end-pair sets is determined in polynomial time. For each final family there are at most $(|W_H|-1)!\le n^{\max\{1,2k\}-1}$ cyclic orders to consider. Each corresponding matching is found in polynomial time by Theorem~\ref{flow}. Since $h,\ell=O(k+1)$ with the parameter $\max\{1,2k\}$, Step 1 takes $n^{O(k+1)}$ time.

Each repetition of Step 2 requires at most two applications of Step 1. There are at most $\lceil\log_2 n\rceil$ repetitions before each contraction and at most $n-2$ contractions. The construction in \eqref{contract} and the expansions in Step 4 take polynomial time. Hence the total time is $n^{O(k+1)}$, as required.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor}]
For each arc $xy\in F$, add a new vertex $v_{xy}$ and arcs $xv_{xy},v_{xy}y$ to $D$, retaining all original arcs. The resulting digraph is semicomplete after deleting the at most $k$ new vertices. A Hamilton cycle of the enlarged digraph uses both arcs incident with every new vertex, so contracting each $(x,y)$-path $xv_{xy}y$ gives a Hamilton cycle of $D$ containing $F$. Conversely, expand each arc of $F$ on such a Hamilton cycle to obtain a Hamilton cycle of the enlarged digraph. Apply Theorem~\ref{main} to the enlarged digraph.

For the avoidance problem let $W$ be the set of all ends of arcs of $F$. Then $|W|\le2k$ and $(D-F)-W$ is semicomplete. Theorem~\ref{main} applied to $D-F$ with parameter $2k$ gives the required algorithm. Both reductions preserve the stated time bound.
\end{proof}

\section{Proof of Theorem~\ref{weighted}}\label{sec:ordered}
\subsection{Sketch of the proof}
Use the same superdigraph $G_h$, sequence \eqref{eq:sequence} and path-merging operation as in the proof of Theorem~\ref{main}. The paths in each family now span only a subset of $P_i$. For each set of end pairs, retain a family with maximum vertex weight. Lemma~\ref{ext} guarantees that this replacement does not change any vertex of a cycle outside $P_i$, and Lemma~\ref{cut} allows us to bound the number of paths without changing the vertex set or the cyclic order of $W$. The final matching determines the maximum weight of a cycle of $G_h$ through $W$. By Lemma~\ref{completion} and nonnegativity of all weights, this weight equals the maximum in $D$. Repeated arc deletions and contractions preserving the maximum then give a cycle of $D$ attaining the maximum weight.

\subsection{An auxiliary lemma}
Let $D,W,k$ be as in Theorem~\ref{weighted}. Adopt the notation of Subsection~3.2 and write $G=G_h(D,W)$. Fix a cyclic order $\sigma$ of $W$ if an order is prescribed. A cycle is \textbf{feasible} if it contains $W$ and, in the case of a prescribed order, is $(W,\sigma)$-ordered. Define the \textbf{weight} of a cycle $C$ to be $\omega(V(C))$. If no feasible cycle exists, the maximum weight is defined to be $-\infty$.

Modify the construction of $\mathcal A_0,\ldots,\mathcal A_d$ in Subsection~3.2 as follows. Each family $\mathcal F\in\mathcal A_i$ spans a subset of $P_i$ and consists of at most $\ell$ disjoint paths. Start with $\mathcal A_0=\{\varnothing\}$. When $P_{i+1}=P_i\cup\{v\}$, allow the operations (i) of the construction and also allow $\mathcal F$ to remain unchanged. When $P_{i+1}=P_i\setminus\{v\}$, apply (ii) if $v\in V(\mathcal F)$ and otherwise retain $\mathcal F$. For every resulting family with $\ell+1$ paths, consider all merges as in Subsection~3.2. For every set of end pairs $\pi(\mathcal F)$ retain a family $\mathcal F$ of maximum weight $\omega(V(\mathcal F))$. Denote the resulting collection by $\mathcal A_{i+1}$.

\begin{lemma}\label{weighted-invariant}
Suppose $G$ has a feasible cycle of maximum weight $\lambda$. For every $0\le i\le d$ there is a feasible cycle $C_i$ of weight $\lambda$ such that $\mathcal P_{P_i}(C_i)\in\mathcal A_i$.
\end{lemma}
\begin{proof}
Proceed by induction on $i$. For $i=0$ the assertion holds for any feasible cycle of maximum weight. Suppose $C_i$ has weight $\lambda$ and $\mathcal P_{P_i}(C_i)\in\mathcal A_i$. If the vertex $v$ for which $P_i\triangle P_{i+1}=\{v\}$ is not on $C_i$, retain the family. Otherwise, as in Lemma~\ref{invariant}, the operations produce $\mathcal P_{P_{i+1}}(C_i)$ (the argument relies only on $W\cap P_{i+1}=\varnothing$ and $W\subseteq V(C_i)$). If the family has $\ell+1$ paths, apply Lemma~\ref{cut}. By \eqref{eq:one}, a considered merge produces $\mathcal P_{P_{i+1}}(C)$ for a feasible cycle $C$ with $V(C)=V(C_i)$. Otherwise take $C=C_i$.

Let $\mathcal F\in\mathcal A_{i+1}$ have $\pi(\mathcal F)=\pi(\mathcal P_{P_{i+1}}(C))$. By the choice of $\mathcal F$, $\omega(V(\mathcal F))\ge \omega(V(\mathcal P_{P_{i+1}}(C)))$. Applying Lemma~\ref{ext} yields a feasible cycle $C'$ of $G$ with $\mathcal P_{P_{i+1}}(C')=\mathcal F$ and
\[
 \omega(V(C'))=\omega(V(C))-\omega(V(C)\cap P_{i+1})+\omega(V(\mathcal F))\ge\lambda.
\]
By maximality of $\lambda$ equality holds. Take $C_{i+1}=C'$.
\end{proof}

\subsection{Proof of Theorem~\ref{weighted}}
\begin{proof}[Proof of Theorem~\ref{weighted}]
We first describe how to determine the maximum weight in any digraph $H$ with a nonempty set $W_H$ of at most $k$ vertices such that $H-W_H$ is semicomplete and with nonnegative vertex weights. Construct $G_h(H,W_H)$ as in Subsection~3.2. For every cycle $C$ in $G_h(H,W_H)$ containing $W_H$, repeated applications of Lemma~\ref{completion} give a cycle $C'$ of $H$ with $V(C)\subseteq V(C')$ and with the same cyclic order of $W_H$. Nonnegativity of the weights implies that the maximum weight of a feasible cycle is the same in the two digraphs.

Construct the modified path families $\mathcal A_i$ in $G_h(H,W_H)$. For every $\mathcal F\in\mathcal A_d$ and every allowed cyclic order of $W_H$, apply Lemma~\ref{matching}. If a perfect matching exists, it gives a feasible cycle of weight $\omega_H(W_H)+\omega_H(V(\mathcal F))$. By Lemma~\ref{weighted-invariant}, the greatest of these weights is the maximum weight of a feasible cycle of $H$. If no such perfect matching exists, no feasible cycle exists.

\textbf{Step 1. Initial construction.}
Start with $(H,W_H,\omega_H)=(D,W,\omega)$. Determine the maximum weight $\lambda$ of a feasible cycle by the preceding construction. If $\lambda=-\infty$, the proof is complete. Otherwise preserve the following properties throughout the subsequent steps: $1\le|W_H|\le k$, $H-W_H$ is semicomplete, $\omega_H$ has nonnegative integer values, and the maximum weight of a feasible cycle in $H$ equals $\lambda$. In the case of a prescribed cyclic order, each contraction also preserves the correspondence with that order.

\textbf{Step 2. Deleting arcs.}
Fix $w\in W_H$. Divide the arcs leaving $w$ as in Step 2 of the proof of Theorem~\ref{main}. At least one of the two deletions preserves the maximum weight $\lambda$, as a maximum-weight feasible cycle uses one arc leaving $w$. Determine the two maximum weights by the weighted path-family construction, retaining a digraph whose maximum is $\lambda$. Repeat until exactly one arc $wu$ leaves $w$. Each repetition preserves the conditions of Step 1.

\textbf{Step 3. Contracting an arc.}
If the cycle $wuw$ exists, contains $W_H$ in the required order and has weight $\lambda$, proceed to Step 4 with this cycle. Otherwise every feasible cycle of maximum weight has length at least three and contains $wu$. Contract $wu$ to $z$ according to \eqref{contract} and set $W_{H'}=(W_H\setminus\{w,u\})\cup\{z\}$. Define the new weights by $\omega_{H'}(z)=\omega_H(w)+\omega_H(u)$ and $\omega_{H'}(x)=\omega_H(x)$ for every $x\in V(H')\setminus\{z\}$. If a cyclic order is prescribed and $u\in W_H$, then $u$ must immediately follow $w$ in the prescribed order; replace the consecutive vertices $w,u$ by $z$. If $u\notin W_H$, replace $w$ by $z$ in the prescribed order.

By \eqref{contract}, expanding $z$ to $wu$ gives a weight-preserving bijection between feasible cycles of $H'$ and feasible cycles of $H$ of length at least three. The only possible cycle of length two containing $wu$ is $wuw$, which was considered before contraction. Hence the maximum weight of a feasible cycle remains $\lambda$. The new weights are nonnegative, $1\le|W_{H'}|\le|W_H|$ and $H'-W_{H'}$ is an induced subdigraph of $H-W_H$. Replace $(H,W_H,\omega_H)$ by $(H',W_{H'},\omega_{H'})$ and return to Step 2. Each contraction reduces the order of $H$ by one, so after at most $n-2$ contractions the order is two, in which case a feasible cycle of weight $\lambda$ must be $wuw$. Thus the procedure terminates.

\textbf{Step 4. Obtaining the maximum-weight cycle in $D$.}
Expand the contracted vertices in reverse order, as in the proof of Theorem~\ref{main}. Each expansion preserves the weight and the required cyclic order of the vertices represented by $W_H$. The resulting cycle is feasible in $D$ and has weight $\lambda$.

\textbf{Time complexity.}
At each change of the set $P_i$, the number of retained families and the number of operations per family have the same bounds as in the proof of Theorem~\ref{main}. The extra operation when a vertex is added is to retain a family unchanged. Every weight is a sum of at most $n$ original weights, so all weight comparisons and additions take time polynomial in the bit length of the original weights. Each computation of the maximum weight therefore takes $n^{O(k)}$ time up to a polynomial factor in that bit length. Step 2 requires at most two such computations per repetition, at most $\lceil\log_2 n\rceil$ repetitions occur before each of at most $n-2$ contractions, and Steps 3 and 4 take polynomial time. The total time satisfies the required bound.
\end{proof}

The longest cycle, and more generally a maximum-weight cycle with no prescribed vertices, can also be found in a digraph $D$ satisfying the hypothesis of Theorem~\ref{main}. Find $W$ as in the proof of Theorem~\ref{main}. For each nonempty subset $Z\subseteq W$, apply Theorem~\ref{weighted} to $D-(W\setminus Z)$ with prescribed set $Z$. This determines the maximum weight of a cycle whose intersection with $W$ is $Z$. For cycles disjoint from $W$, apply Theorem~\ref{weighted} to the semicomplete digraph $D-W$ with each possible one-vertex prescribed set (if $|V(D-W)|<2$, there is no such cycle). Since $|W|\le\max\{1,2k\}$, these computations preserve the $n^{O(k+1)}$ time bound. In addition, to require a cycle to contain an arbitrary set $X\subseteq V(D)$, add $1+\omega(V(D))$ to the weight of each vertex of $X$. An optimum cycle contains $X$ if one exists; among all cycles containing $X$, the modification adds the same constant to the original weight. This gives the maximum-weight cycle containing $X$ whenever one exists.

\section*{Declaration of generative AI assistance}
ChatGPT was used to revise the exposition, check and reorganize the proofs, examine small instances and prepare the figures.

\end{document}